%% file: even-beta-counts.tex
\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Explicit lower bounds for the number of irrational even beta values},
 pdfauthor={twinheterodox},pdfcreator={LaTeX},
 pdfsubject={An explicit irrationality count for every even endpoint at least 160}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Zp}{\Z_{(p)}}
\newcommand{\ep}{\mathrm e}
\newcommand{\ch}{\chi_4}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Res}{Res}
\title{\Large Explicit lower bounds for the number of irrational even beta values}
\author{twinheterodox\\[2pt]\normalsize Prepared with Codex}
\date{4 November 2026}
\begin{document}
\maketitle
\begin{abstract}
For every even integer $s\ge160$, we prove that at least
\(\left\lfloor\pi\sqrt{2/135}\,\sqrt{s/\log s}\right\rfloor\)
of the numbers $\beta(2),\beta(4),\ldots,\beta(s)$ are irrational,
where $\beta$ is the Dirichlet beta function. We also give sharper
finite endpoints for specified counts of irrational values.
\end{abstract}
\input{sections/introduction}
\input{sections/construction}
\input{sections/gram}
\input{sections/arithmetic}
\input{sections/decay}
\input{sections/dilation}
\input{sections/contradiction}
\input{sections/endpoints}
\input{sections/count}
\appendix
\input{sections/checks}
\input{sections/earlier-count}

\input{references}
\end{document}

%% file: sections/introduction.tex
\section{Introduction}

For $u>1$, the Dirichlet beta function is
\[
 \beta(u)=\sum_{k=0}^{\infty}\frac{(-1)^k}{(2k+1)^u}
         =1-\frac1{3^u}+\frac1{5^u}-\cdots.
\]
Its values at positive odd integers are nonzero rational multiples
of powers of $\pi$, and hence transcendental. The arithmetic of
its even values is much less understood.

For an even positive integer $s$, write
\[
 I(s)=\#\{j:1\le j\le s/2,\ \beta(2j)\notin\Q\}
\]
for the number of irrational values among
$\beta(2),\beta(4),\ldots,\beta(s)$.

In \cite{Tind} we proved that the rational span of
$\beta(2),\beta(4),\ldots,\beta(s)$ has dimension at least
$0.21\sqrt{s/\log s}$ for sufficiently large even $s$.
The same lower bound holds for $I(s)$; see Appendix~\ref{app:earlier-count}.

Here we show that an irrationality bound of the same shape and
a better constant is valid from a small explicit value of $s$.
In particular, Theorem~\ref{thm:main} gives a stronger count for
every even $s\ge160$. We use the constant\footnote{Replacing $c$ by
$0.358$ gives a bound of the same shape for every even $s\ge64$,
giving one irrational value at $64$, but only two rather than three
at $364$. For $64\le s\le158$, this follows from $I(64)\ge1$
(Section~\ref{sec:endpoints}) and
$0.358\sqrt{158/\log158}<2$; for $s\ge160$, use
Theorem~\ref{thm:main}.}
\[
 c=\pi\sqrt{\frac{2}{135}}=0.3823824806363651\ldots.
\]
All logarithms in this paper are natural.

\begin{theorem}\label{thm:main}
For every even integer $s\ge160$,
\begin{equation}\label{eq:main}
 I(s)\ge\left\lfloor c\sqrt{\frac{s}{\log s}}\right\rfloor.
\end{equation}
\end{theorem}
For every even $s\ge42\,170$, we will also prove the bound without the
floor.

The construction gives more precise information at individual
endpoints.  For each column below, at least $B$ of the even beta
values through $\beta(s)$ are irrational. For comparison, the last row
shows the expression inside the floor in \eqref{eq:main}, rounded to
two decimal places.
\begin{center}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$B$&2&3&4&5&6&7&8&9&10\\
\midrule
$s$&160&364&588&1030&1296&1992&2502&3260&3828\\
\addlinespace[2pt]
$c\sqrt{s/\log s}$&2.15&3.00&3.67&4.66&5.14&6.19&6.84&7.68&8.24\\
\bottomrule
\end{tabular}
\end{center}
At $s=160$ and $s=364$, the expression inside the floor is
$2.147\ldots$ and $3.004\ldots$ respectively. Hence the uniform
bound~\eqref{eq:main} matches the counts in the table at these endpoints.
At $s=588$, the uniform bound gives $I(588)\ge3$ after taking the
floor of $3.67\ldots$, whereas applying the construction with
parameters chosen for this endpoint gives $I(588)\ge4$.

\subsection{A finite endpoint for every requested count}

We prove the main theorem by first giving an endpoint for every
positive integer $B$. Let $\varphi$ be Euler's totient function,
with $\varphi(1)=1$.

\begin{theorem}\label{thm:family}
For every integer $B\ge1$, put
\begin{equation}\label{eq:family}
 D_B=\sum_{d=1}^B\varphi(d),\qquad
 s_B=2\left\lceil D_B\left(33+\frac{45}{2}\log B\right)\right\rceil.
\end{equation}
Then $I(s_B)\ge B$. The sharper endpoints in the preceding table
also hold.
\end{theorem}

The quantity $D_B$ counts the distinct reduced fraction classes needed
for the $B$ grids in our construction. It grows quadratically in $B$;
the endpoint has size $B^2\log B$. Inverting this relation produces
the square root in Theorem~\ref{thm:main}.
The formula for $c$ is also of interest in its own right.
The $\pi$ and the factor $3$ in $135=3\cdot45$ come from
$D_B\sim(3/\pi^2)B^2$, the asymptotic count of reduced fractions.
The factor $45$ comes from balancing
denominator growth against decay, and the factor $2$ from
inverting the quadratic growth in $B$.
Section~\ref{sec:count}
makes the inversion explicit, including the constant and the small
endpoints.

\subsection{Related constructions}

Lai and Yu~\cite{LY20} obtained lower bounds of order
$\sqrt{s/\log s}$ for the number of irrational odd zeta values,
using rational functions whose zeros are arranged on rational grids.
Kumar and Tosi~\cite[Theorem~1]{KT26} adapt this approach to real
Dirichlet characters. For the beta function, their stated asymptotic
coefficient is $1.1510775\ldots$, with the starting endpoint depending
on the chosen loss in that coefficient. Theorem~\ref{thm:main} gives
a fixed bound at every even endpoint from $160$ onward.

The rational-function construction and coefficient elimination used
here build on these methods. The separation of coefficients by an
auxiliary prime has an antecedent in Lai and Sprang~\cite{LS25}.
A positive Gram matrix supplies the needed rank for every $B$. We give the
denominator, decay and prime-dilation arguments in full.

\subsection{How the contradiction will arise}

Fix $B$ and an even endpoint $s$. Suppose that fewer than $B$ of
the listed beta values are irrational. We construct $B$ sequences
of linear forms, indexed by positive odd integers $n$, of the shape
\begin{equation}\label{eq:preview}
 F_{n,b}=q_b(n)+\sum_{\substack{2\le i\le s\\i\text{ even}}}
                  b^i\rho_i(n)\beta(i),\qquad 1\le b\le B,
\end{equation}
with rational coefficients. The coefficient column at $\beta(i)$
is a scalar multiple of the fixed vector
$(1^i,2^i,\ldots,B^i)^{\mathsf T}$. Fixed integer weights on the
$B$ forms can therefore cancel any $B-1$ specified beta terms
at every index $n$. Choosing these terms to include the possible
irrational values produces a sequence of rational numbers.

For example, when $B=3$, the combination
$15F_{n,1}-6F_{n,2}+F_{n,3}$ cancels the coefficients at
$\beta(2)$ and $\beta(4)$, since
$15-6\cdot2^i+3^i=0$ for $i=2,4$. The same weights work for
every $n$ because the factor $\rho_i(n)$ is shared by the forms.

We bound the growth of a common denominator for the coefficients
and choose the parameters so that the forms decay faster than this
denominator grows. The rational beta values that remain after
cancellation contribute only a fixed additional denominator.
Thus the fixed combination, after clearing all denominators, gives
a sequence of integers tending to zero. To obtain a contradiction,
we must show that infinitely many of these integers are nonzero.

The cancellation weights can be chosen with a nonzero last entry.
Indeed, the first $B-1$ coordinates of the chosen power vectors
form a nonsingular generalized Vandermonde matrix
(Section~\ref{sec:contradiction}). We therefore arrange the constant
vector at the first index to have only its last coordinate nonzero:
\begin{equation}\label{eq:target}
 (q_1(1),\ldots,q_B(1))=\eta e_B,\qquad \eta\ne0,
\end{equation}
where $e_B=(0,\ldots,0,1)$. The combined form then has a nonzero
constant term at $n=1$. A congruence at indices $n=p$, for arbitrarily large primes
$p$, transfers this nonvanishing: after a suitable scaling, the
constant term survives modulo $p$ and all remaining beta terms
vanish. We obtain nonzero integers tending to zero, which is
impossible.

The main construction is the choice of \eqref{eq:target}. We find
$B$ polynomial multipliers whose constant vectors form a rational
invertible matrix. Its entries are integrals of products of
independent polynomials against one positive weight. This proves
invertibility for every $B$ and allows us to prescribe the seed
constant vector. The remaining sections check that these multipliers
preserve the denominator and decay estimates needed for the
contradiction.

%% file: sections/construction.tex
\section{Rational functions on the required grids}\label{sec:construction}

\subsection{Zeros, poles and reflection}

The $b$th form will be an alternating sum over the points $j/b$ with
$j$ odd. We need numerator zeros at the initial points of every such
grid, both to remove their contribution to the sum and to control
the denominators of its rational constant. The signs on odd summation
indices repeat after a shift by $4$, so poles at $0,-4,\ldots,-4n$
allow each partial-fraction sum to be shifted back to the beta series.
The distinct fraction classes that occur for $1\le b\le B$ are
\[
 \Theta=\left\{\frac ad:1\le d\le B,\ 1\le a\le d,\ (a,d)=1\right\}.
\]
The integer class is represented by $1$. Thus $|\Theta|=D_B$.
For example, at $B=3$ the classes are $1,1/2,1/3,2/3$.

Fix an integer $r\ge3$. If the rightmost zero at index $n$ is $rn$,
reflection about $-2n$, the midpoint of the pole interval, puts the
leftmost zero at $-(r+4)n$. The zero interval therefore has length
$(2r+4)n$. Abbreviate
\[
 D=D_B,\qquad L=2r+4,\qquad S=s+1,
 \qquad S>DL,
\]
where $s$ is even. The integer $r$ controls the length of the initial
zero interval. To normalize the denominators of each fraction class,
put
\begin{equation}\label{eq:K}
 A_d=d^L\prod_{p\mid d}p^{\lceil L/(p-1)\rceil},\qquad
 K=\prod_{\theta\in\Theta}A_{\operatorname{den}(\theta)},
\end{equation}
where the first product is over primes and
$\operatorname{den}(\theta)$ is the reduced denominator. The
progression estimate in Section~\ref{sec:arithmetic} explains this
normalization.

For every positive odd integer $n$, define
\begin{align}
 P_n(t)&=(t-rn)\prod_{\theta\in\Theta}
                    \prod_{j=0}^{Ln-1}(t-rn+j+\theta),\label{eq:P}\\
 C_n&=4^{Sn}K^n\frac{((n+1)!)^S}{(n!)^{DL}},
 &R_n(t)&=\frac{C_nP_n(t)}{\prod_{h=0}^n(t+4h)^S}.
 \label{eq:R}
\end{align}
The zero set of $P_n$ consists of the required grid points in
$[-(r+4)n,rn]$. All these zeros are simple. In particular, one zero
cancels at every denominator point $0,-4,\ldots,-4n$, leaving pole
order at most $s$.

Reflection about the midpoint $-2n$ preserves the zero set.
The numerator has odd degree, so
$P_n(-4n-t)=-P_n(t)$. Since $n$ is odd, the $n+1$ denominator
factors give no sign change. Hence
\[
 R_n(-4n-t)=-R_n(t).
\]
We will multiply $R_n$ by an integer polynomial $W_n$ that is also
odd about $-2n$. The product $T_n=W_nR_n$ will then be reflection
invariant. This symmetry is what removes the odd beta coefficients.
The polynomial $W_n$ will have a fixed homogeneous degree $E<s$
in the variables $n,t$.

\subsection{The criterion to be proved}

To prove decay, we estimate the largest terms in the alternating
sums of $T_n$. The rational number $u$ below bounds where their
exponential size is largest, with distance from the last zero $rn$
measured in units of $n$. Once that location is bounded, the quantity
$U$ bounds the fourth power of the exponential rate after clearing
denominators. Thus the two inequalities locate the maximum and
make the cleared forms tend to zero. The bound $\ep<68/25$ keeps
the criterion rational.

\begin{proposition}\label{prop:criterion}
With the preceding notation, suppose that a positive rational $u$
satisfies
\begin{align}
 f(u)&=\left(\frac{u+L}{u}\right)^{4D}
          \left(\frac{u+r}{u+r+4}\right)^S<1,
          \label{eq:f-criterion}\\
 U&=\left(\frac{68}{25}\right)^{4S}K^4(L+u)^{4DL}4^{4S}
          \left(\frac{r^r}{(r+4)^{r+4}}\right)^S<1.
          \label{eq:U-criterion}
\end{align}
Then $I(s)\ge B$.
\end{proposition}

Section~\ref{sec:gram} constructs the seed constant vector,
Sections~\ref{sec:arithmetic}--
\ref{sec:dilation} prove the arithmetic and analytic estimates, and
Section~\ref{sec:contradiction} completes the contradiction. In
Section~\ref{sec:endpoints} we choose parameters satisfying these
inequalities uniformly in $B$.

%% file: sections/gram.tex
\section{Prescribing the constant vector by a Gram matrix}\label{sec:gram}

\subsection{The seed constants as residues}

At $n=1$ the only poles are $0$ and $-4$. This makes it possible
to express the rational constants by integrals along the vertical
line halfway between the poles. We first identify the rational
kernels that occur in these integrals.

To write alternating sums over odd integers compactly, let $\ch(k)$
be $0$ for even $k$, $1$ for $k\equiv1\pmod4$, and $-1$ for
$k\equiv3\pmod4$. Thus $\ch$ records the signs in the beta series.
It is periodic with period $4$ and multiplicative.

Let $T$ be a proper rational function with poles at $0,-4$, invariant
under $t\mapsto-4-t$, with partial fractions
\[
 T(t)=\sum_{i=1}^s\frac{a_i}{t^i}
         +\sum_{i=1}^s\frac{(-1)^ia_i}{(t+4)^i}.
\]
In $\sum_{k\ge1}\ch(k)T(k/b)$, shifting the second pole's sum
by $4b$ leaves the signs unchanged and removes its first $4b$
terms. The rational constant is therefore
\[
 q_b=-\sum_{i=1}^s(-1)^ia_ib^i
                           \sum_{k=1}^{4b}\frac{\ch(k)}{k^i}.
\]
Introduce the kernel
\[
 H_b(t)=\sum_{\substack{1\le k<4b\\k\text{ odd}}}
                         \frac{\ch(k)}{t+k/b}.
\]
The coefficient of $t^{i-1}$ in $(t+k/b)^{-1}$ is
$(-1)^{i-1}(b/k)^i$, so
\begin{equation}\label{eq:residue-constant}
 q_b=\Res_{t=0}T(t)H_b(t).
\end{equation}

On the midpoint line $t=-2+iy$, pair the terms indexed by $k$
and $4b-k$. Their distances from the midpoint have opposite signs,
as do their character weights. The result is a real rational
function of $y^2$:
\begin{equation}\label{eq:gb}
 H_b(-2+iy)=g_b(y^2),\qquad
 g_b(x)=-2\sum_{j=1}^b(-1)^{b-j}
                  \frac{(2j-1)/b}{x+((2j-1)/b)^2}.
\end{equation}
We will give these kernels a common positive denominator and use
their numerators as multiplier polynomials. This makes the constant
matrix an integral of products with one common weight.

\begin{example}\label{ex:two-kernels}
For $B=2$,
\[
 g_1(x)=-\frac2{x+1},\qquad
 g_2(x)=\frac1{x+1/4}-\frac3{x+9/4}.
\]
With $Q(x)=(x+1)(4x+1)(4x+9)$, write $g_b=h_b/Q$. Then
\[
 h_1(x)=-2(4x+1)(4x+9),\qquad
 h_2(x)=8(x+1)(3-4x).
\]
The four entries of the constant matrix will be integrals of
$h_1^2,h_1h_2,h_2h_1,h_2^2$ against the same positive weight.
This is the reason for choosing the kernel numerators as multipliers.
\end{example}

\subsection{Independent integer polynomials}

Let $\mathcal A$ be the set of distinct positive pole distances:
\[
 \mathcal A=\left\{\frac{2j-1}{b}:1\le b\le B,\ 1\le j\le b\right\},
 \qquad N=|\mathcal A|,\qquad J=N-1.
\]
For $a=v/d\in\mathcal A$, always use the reduced numerator and
denominator. Define
\begin{equation}\label{eq:Q-h}
 Q(x)=\prod_{v/d\in\mathcal A}(d^2x+v^2),\qquad
 h_b(x)=Q(x)g_b(x).
\end{equation}
Then $Q(x)>0$ for $x\ge0$, and $h_b\in\Z[x]$ has degree at most
$J$. Indeed, each summand of $g_b$ is of the form
$\pm2vd/(d^2x+v^2)$, whose denominator divides $Q$.

\begin{lemma}\label{lem:kernel-independence}
The polynomials $h_1,\ldots,h_B$ are linearly independent over $\R$.
Moreover,
\begin{equation}\label{eq:N-bound}
 N=D+\sum_{\substack{d\le B\\d\text{ even}}}\varphi(d)\le2D.
\end{equation}
\end{lemma}
\begin{proof}
In a nonzero relation among the $g_b$, choose the largest index $b$
with nonzero coefficient. The function $g_b$ has a pole at
$x=-1/b^2$. Every earlier $g_a$ is regular there, since all its
positive pole distances are at least $1/a>1/b$. This is impossible.
Multiplication by $Q$ preserves independence.

The elements of $\mathcal A$ are exactly the reduced fractions
$v/d$ with $d\le B$, $v$ odd and $0<v<2d$. There are $\varphi(d)$
such numerators for odd $d$, and $2\varphi(d)$ for even $d$.
Summing gives \eqref{eq:N-bound}.
\end{proof}

At the seed, $-(t+2)^2=y^2$ on the midpoint line. The multiplier
$(t+2)h_b(-(t+2)^2)$ therefore produces the desired factor $h_b(y^2)$
there, while its odd factor $t+2$ makes the product with $R_1$
reflection invariant. To lift this choice to every odd index, we
make it homogeneous in $n,t$:
\begin{align}
 W_{n,b}(t)
 &=n^{2J}(t+2n)h_b\!\left(-\frac{(t+2n)^2}{n^2}\right)\notag\\
 &=\sum_{k=0}^J h_{b,k}(-1)^k n^{2J-2k}(t+2n)^{2k+1},
 \qquad h_b(x)=\sum_{k=0}^J h_{b,k}x^k.\label{eq:W}
\end{align}
The expanded expression shows that the coefficients are integers.
Each term has the same total degree in $n,t$:
\begin{equation}\label{eq:E}
 E=2J+1=2N-1\le4D-1<s.
\end{equation}
The last inequality follows from $S>DL$ and $L\ge10$.
These polynomials are odd about $-2n$ and satisfy the useful scaling
identity
\begin{equation}\label{eq:homogeneity}
 W_{mp,b}(pt)=p^E W_{m,b}(t).
\end{equation}
The degree bound ensures decay at infinity; the scaling identity
will control prime dilation.

\subsection{The common positive weight}

Let $M_{b,j}$ be the $b$th rational constant associated with
$W_{1,j}R_1$. We now prove that the matrix $M=(M_{b,j})$ is
nonsingular.

Write $z=t+2$. The monic numerator $P_1$ has simple real roots and
is odd in $z$, so for a set $\Lambda$ of $DL/2$ positive rational
numbers,
\[
 P_1(t)=z\prod_{\alpha\in\Lambda}(z^2-\alpha^2).
\]
On the line $t=-2+iy$, the denominator $t^S(t+4)^S$ is
$-(y^2+4)^S$, since $S$ is odd. Substitution gives
\begin{equation}\label{eq:midpoint-value}
 W_{1,j}(-2+iy)R_1(-2+iy)
 =(-1)^{DL/2}C_1
  \frac{y^2\prod_{\alpha\in\Lambda}(y^2+\alpha^2)}{(y^2+4)^S}
  h_j(y^2).
\end{equation}

Every pole of $H_b$ is a point $-k/b\in(-4,0)$ where $P_1$ vanishes.
These poles cancel in $W_{1,j}R_1H_b$, leaving only $0$ and $-4$.
Close the upward midpoint line by a large semicircle to its right.
The contour encloses $0$ clockwise, so the residue theorem and
\eqref{eq:residue-constant} give
\begin{equation}\label{eq:Gram}
 M_{b,j}=\frac{\sigma C_1}{2\pi}
    \int_{-\infty}^{\infty}\omega(y)h_b(y^2)h_j(y^2)\,dy,
 \qquad \sigma=(-1)^{DL/2+1},
\end{equation}
where
\[
 \omega(y)=\frac{y^2\prod_{\alpha\in\Lambda}(y^2+\alpha^2)}
                  {(y^2+4)^S Q(y^2)}.
\]
For completeness, $H_b(t)=O(t^{-2})$ because its character weights
sum to zero. The contour integrand therefore has degree at most
$DL+2N-2S-2<-2$ at infinity. The arc integral vanishes, and the
integral in \eqref{eq:Gram} converges absolutely.

The weight $\omega(y)$ is positive for every real $y\ne0$.
For a nonzero real vector $v$, Lemma~\ref{lem:kernel-independence}
shows that $\sum_bv_bh_b$ is a nonzero polynomial. Consequently
\[
 \sigma v^{\mathsf T}Mv
 =\frac{C_1}{2\pi}\int_{-\infty}^{\infty}
      \omega(y)\left(\sum_bv_bh_b(y^2)\right)^2\,dy>0.
\]
Thus $\sigma M$ is positive definite and $M$ is nonsingular.

The entries of $M$ are rational, being constants of rational partial
fractions. We can therefore choose fixed integers $c_1,\ldots,c_B$
such that
\[
 M(c_1,\ldots,c_B)^{\mathsf T}=\eta e_B,\qquad \eta\in\Q\setminus\{0\}.
\]
For all positive odd $n$, set
\begin{equation}\label{eq:T}
 W_n=\sum_{j=1}^B c_jW_{n,j},\qquad T_n=W_nR_n.
\end{equation}
This gives the prescribed seed vector \eqref{eq:target}. The
coefficients $c_j$ choose one multiplier $W_n$ shared by all $B$
forms. The weights introduced in Section~\ref{sec:contradiction}
will combine those forms to cancel specified beta terms.
The $c_j$ remain fixed as $n$ varies. Their size can affect
fixed constants in estimates, but not the exponential decay rate.

%% file: sections/arithmetic.tex
\section{The linear forms and their denominators}\label{sec:arithmetic}

\subsection{Extracting the beta coefficients}

The function $T_n$ in \eqref{eq:T} is reflection invariant and has
pole order at most $s$ at each of $0,-4,\ldots,-4n$. Its degree
at infinity is at most $-(S-DL)n-s+E$. Thus it has a partial-fraction
expansion
\begin{equation}\label{eq:partials}
 T_n(t)=\sum_{h=0}^n\sum_{i=1}^s\frac{a_{i,h}(n)}{(t+4h)^i},
 \qquad \rho_i(n)=\sum_{h=0}^n a_{i,h}(n).
\end{equation}
Reflection gives $a_{i,n-h}(n)=(-1)^ia_{i,h}(n)$, so
$\rho_i(n)=0$ for odd $i$.

For $1\le b\le B$, define the absolutely convergent alternating sum
\begin{equation}\label{eq:F}
 F_{n,b}=\sum_{k=0}^{\infty}(-1)^k
                   T_n\!\left(\frac{2k+1}{b}\right)
        =\sum_{j\ge1}\ch(j)T_n(j/b).
\end{equation}
In the term belonging to the pole $-4h$, replace $j$ by $j+4bh$.
The character is unchanged, since $4bh$ is a multiple of its period.
Therefore
\begin{align}
 F_{n,b}&=q_b(n)+\sum_{\substack{2\le i\le s\\i\text{ even}}}
                     b^i\rho_i(n)\beta(i),\label{eq:forms}\\
 q_b(n)&=-\sum_{h=0}^n\sum_{i=1}^s a_{i,h}(n)b^i
                       \sum_{j=1}^{4bh}\frac{\ch(j)}{j^i}.
                       \label{eq:q}
\end{align}
For $i=1$, each individual shifted character series converges
conditionally. There are only finitely many partial-fraction sums,
so the decomposition remains valid, and its total coefficient at
$\beta(1)$ vanishes by reflection. At $n=1$, \eqref{eq:q} is precisely
the seed constant used in Section~\ref{sec:gram}.

\subsection{A progression estimate for numerator blocks}

We need one common multiplier that makes the coefficients and constants
integral. Put
\[
 d_n=\lcm(1,\ldots,n),\qquad \delta_n=4d_n.
\]
The key point is that taking a Taylor coefficient of order $k$ loses
at most $k$ prime-power contributions at each level. The power
$d_n^k$ restores them.

\begin{lemma}\label{lem:progression}
For $\theta=a/d\in\Theta$, define
\[
 B_\theta(t)=\frac{A_d^n}{(n!)^L}
                  \prod_{j=0}^{Ln-1}(t-rn+j+a/d).
\]
For every integer $v$ and every $k\ge0$,
\begin{equation}\label{eq:block-integrality}
 d_n^k[t^k]B_\theta(t+v)\in\Z.
\end{equation}
\end{lemma}
\begin{proof}
First clear the factor $d$ in every denominator. The factor $d^{Ln}$
in $A_d^n$ does this exactly. Fix a prime $q$ not dividing $d$.
In the resulting progression of integer constants, divide the $Ln$
terms into $L$ blocks of length $n$. At each level $q^e\le n$,
each block contains at least $\lfloor n/q^e\rfloor$ divisible
constants. A term in the coefficient of $t^k$ replaces $k$ of these
constants by variable coefficients. It therefore removes at most
$k$ contributions at each level. Summing over $e$ gives valuation
at least
\[
 L v_q(n!)-k v_q(d_n).
\]
The factors $(n!)^{-L}$ and $d_n^k$ compensate for this bound.
A term retaining a zero constant is zero and needs no estimate.

If $q\mid d$, the cleared constants are units at $q$. The extra
factor in $A_d^n$ has valuation
$n\lceil L/(q-1)\rceil\ge Ln/(q-1)\ge L v_q(n!)$.
It covers the factorial denominator. These arguments apply to
each coefficient term, proving \eqref{eq:block-integrality}.
\end{proof}

\begin{proposition}\label{prop:denominators}
For every positive odd $n$,
\begin{equation}\label{eq:denominators}
 \delta_n^{S-i}a_{i,h}(n)\in\Z,\qquad
 \delta_n^{S-i}\rho_i(n)\in\Z,\qquad
 \delta_n^S q_b(n)\in\Z.
\end{equation}
\end{proposition}
\begin{proof}
Write $B_n(t)=K^nP_n(t)/(n!)^{DL}$. Suppress the index $n$ on
$a_{i,h}$. Expanding at the pole $-4h$ gives
\begin{align}
 a_{i,h}={}&(n+1)^S(-1)^{Sh}\binom nh^S\notag\\[-2pt]
 &\quad\times[t^{S-i}]
 \left\{W_n(t-4h)B_n(t-4h)
       \prod_{k\ne h}\left(1+\frac{t}{4(k-h)}\right)^{-S}\right\}.
 \label{eq:local-coefficient}
\end{align}
To see the normalization, the constants from the other poles have
product $4^{Sn}(-1)^{Sh}(h!(n-h)!)^S$. Their power of $4$ cancels
the factor $4^{Sn}$ in $C_n$, leaving the integer prefactor in
\eqref{eq:local-coefficient}.

Every $4(k-h)$ divides $\delta_n$, and $W_n$ is an integer
polynomial. Lemma~\ref{lem:progression}, followed by the binomial
series for the remaining factors, proves the first bound in
\eqref{eq:denominators}. Summing in $h$ proves the second.

The last bound needs the numerator zeros as well as the coefficient
bounds. Fix an odd $j\le4bh$ and put $t_0=j/b-4h$. This is a
numerator zero in $(-4n,0)$ and is not a pole. Hence
\begin{equation}\label{eq:grouping}
 \sum_i\frac{a_{i,h}}{(j/b)^i}
   =-\sum_{k\ne h}\sum_i
                 \frac{a_{i,k}}{(j/b+4(k-h))^i}.
\end{equation}
At a prime $q$, let $v=v_q(\delta_n)$ and write
$x_k=j/b+4(k-h)$. At most one $x_k$ has valuation greater than
$v$: otherwise the difference of two such terms,
$4(k-\ell)$, would also have valuation greater than $v$, although
it divides $\delta_n$. The coefficient bound gives
\begin{equation}\label{eq:group-valuation}
 v_q\!\left(\frac{\delta_n^S a_{i,k}}{x_k^i}\right)
          \ge i\bigl(v-v_q(x_k)\bigr).
\end{equation}
If $v_q(x_h)\le v$, the scaled left side of \eqref{eq:grouping}
is $q$-integral. Otherwise all groups on the right are $q$-integral,
so the left side is again $q$-integral. This holds at every prime.
Summing these integral groups with the signs in \eqref{eq:q}
proves $\delta_n^S q_b(n)\in\Z$.
\end{proof}

The grouping is important: the summands with a fixed $i$ need not
be integral separately. For example, at $n=1$, $b=3$, $h=1$,
$j=5$, the zero $T_1(-7/3)=0$ gives
\[
 \sum_i a_{i,1}(1)\left(\frac35\right)^i
   =-\sum_i a_{i,0}(1)\left(-\frac37\right)^i.
\]
The right side is integral at $5$, by the coefficient bounds, so
the powers of $5$ in the left-side denominators cancel after the
terms are grouped. Equation~\eqref{eq:grouping} makes this
cancellation available at every index and every prime.

%% file: sections/decay.tex
\section{Decay after clearing denominators}\label{sec:decay}

Clearing denominators multiplies each form by $\delta_n^S$.
The prime number theorem gives $\delta_n^{1/n}\to\ep$, so it
suffices to bound the $n$th-root limsup of $|F_{n,b}|$ strictly below
$\ep^{-S}$. We estimate the alternating sums by their absolute
values. The initial grid points are zeros,
and the remaining terms lie to the right of $rn$, where $R_n$ is
positive. The polynomial $W_n$ has fixed degree and will not change
the exponential rate.

\subsection{The exponential profile}

We measure distance beyond the last zero in units of $n$, writing
$t=nx$. The function $\Phi(x)$ below records the exponential
size of $R_n(rn+t)$ at that scaled position.
For $t>0$, the numerator and denominator products have the gamma
representations
\begin{align*}
 P_n(rn+t)&=t\prod_{\theta\in\Theta}
                  \frac{\Gamma(t+Ln+\theta)}{\Gamma(t+\theta)},\\
 \prod_{h=0}^n(rn+t+4h)
   &=4^{n+1}\frac{\Gamma(((r+4)n+t)/4+1)}{\Gamma((rn+t)/4)}.
\end{align*}
Together with the factorials in $C_n$, Stirling's formula gives
\begin{align}
 \Phi(x)&=\lim_{\substack{n\to\infty\\n\text{ odd}}}
                    \frac1n\log R_n(n(r+x))\notag\\
 &=\log K+D\bigl((x+L)\log(x+L)-x\log x\bigr)\notag\\
 &\quad-\frac S4\bigl((x+r+4)\log(x+r+4)
                         -(x+r)\log(x+r)\bigr)+S\log4.
 \label{eq:Phi}
\end{align}
The coefficient of $n\log n$ from the factorials is $S-DL$;
the product ratio contributes its negative. The linear Stirling
terms also cancel. The remaining expression is \eqref{eq:Phi}.

Let $f$ be the function in \eqref{eq:f-criterion}. Direct
differentiation gives $4\Phi'(x)=\log f(x)$. The derivative of
$\log f$ has positive denominator and numerator
\[
 4\bigl((S-DL)x^2+L(S-DL)x-DLr(r+4)\bigr).
\]
This quadratic has exactly one positive zero. Thus $\log f$ first
decreases and then increases. It starts at $+\infty$ and approaches
$0$ from below, with leading term $-4(S-DL)/x$. Consequently it
has exactly one zero $x_0>0$, where $\Phi$ attains its global
maximum. The identity $\Phi'(x_0)=0$ simplifies that maximum to
\begin{equation}\label{eq:G}
 G=\exp(\Phi(x_0))
  =K(x_0+L)^{DL}4^S
        \left(\frac{(x_0+r)^r}{(x_0+r+4)^{r+4}}\right)^{S/4}.
\end{equation}

\subsection{Summing the profile and controlling the tail}
\label{sec:profile-sum}

Fix $A>0$. We must allow $t$ to stay as small as $1/B$ while
$n$ grows. Only the gamma factors $\Gamma(t+\theta)$ can have
bounded arguments. Stirling's formula for $t\ge1$ and continuity
on the compact interval $[1/B,1]$ give, uniformly for
$\theta\in\Theta$,
\[
 \log\Gamma(t+\theta)=t\log t-t+O_B(\log(2+t)),
 \qquad t\ge1/B.
\]
All other gamma arguments grow proportionally to $n$ on
$1/B\le t\le An$. Their logarithmic errors are $O_A(\log n)$,
as are the error above and the extra term $\log t$ from $P_n$.
Substitution in the gamma formulas therefore gives the uniform estimate
\[
 \log R_n(rn+t)=n\Phi(t/n)+O_A(\log n),
                       \qquad 1/B\le t\le An.
\]
The lower endpoint $1/B$ is sufficient: the first nonzero point on
any of our grids lies at least that distance beyond $rn$.
Homogeneity gives $|W_n(rn+t)|=O_A(n^E)$ on this range, which
contains $O_A(n)$ grid points. Their absolute sum therefore has
$n$th-root limsup at most $G$.

We also need a bound uniform over the infinite tail. Set
\begin{equation}\label{eq:tau}
 \tau=s-E>0,
\end{equation}
and take $A\ge\max(L,r+2)$. For $t\ge An$, each numerator factor
is at most $2t$, each denominator factor is at least $t$, and
$|W_n(rn+t)|\le C t^E$ for a fixed constant $C$. Thus
\[
 |T_n(rn+t)|\le C C_n2^{DLn+1}
                      t^{-(S-DL)n-\tau}.
\]
For $q_n=(S-DL)n+\tau>1$, the tail on a grid of spacing $1/b$
is bounded by a first term and an integral:
\[
 \sum_{\substack{t\text{ on the grid}\\t\ge An}}t^{-q_n}
 \le(An)^{-q_n}+b\frac{(An)^{1-q_n}}{q_n-1}.
\]
Stirling's formula for $C_n$ then gives the tail $n$th-root bound
\begin{equation}\label{eq:tail}
 4^S K2^{DL}\ep^{-(S-DL)}A^{-(S-DL)}.
\end{equation}
The powers of $n^{S-DL}$ from the factorials cancel the corresponding
powers from $(An)^{-(S-DL)n}$. Since $S>DL$, the bound in
\eqref{eq:tail} tends to zero as $A$ grows. Combining the bounded
range with the tail proves
\begin{equation}\label{eq:uncleared-decay}
 \limsup_{\substack{n\to\infty\\n\text{ odd}}}|F_{n,b}|^{1/n}\le G.
\end{equation}

\subsection{The two rational inequalities imply decay}

The estimate \eqref{eq:uncleared-decay} reduces the required
decay to $\ep^S G<1$.
If $f(u)<1$, the description of $f$ above implies $x_0<u$.
Also
\[
 \frac{(x+r)^r}{(x+r+4)^{r+4}}
\]
decreases for $x\ge0$: its logarithmic derivative is
$-4x/((x+r)(x+r+4))$. Finally, the exponential series gives
\[
 \ep<\frac{163}{60}+\frac7{4320}<\frac{68}{25}.
\]
Using these bounds in \eqref{eq:G} yields
$(\ep^S G)^4<U$, where $U$ is the rational expression in
\eqref{eq:U-criterion}. We have proved the following consequence
of the two conditions in Proposition~\ref{prop:criterion}:
\begin{equation}\label{eq:cleared-decay}
 \limsup_{\substack{n\to\infty\\n\text{ odd}}}
            |\delta_n^S F_{n,b}|^{1/n}<1.
\end{equation}
The same conclusion holds for every fixed integer combination of
the $B$ forms.

%% file: sections/dilation.tex
\section{Prime dilation and nonvanishing}\label{sec:dilation}

The preceding estimates will make the rational combinations small.
We now show how the nonzero seed constant prevents them from being
zero at every large index. The coefficient of $1$ and the beta
coefficients scale differently at indices divisible by a large prime.
After one common scaling, the seed constant survives modulo that
prime, while every beta coefficient vanishes.

For a prime $p$, write
$\Zp=\{a/b\in\Q:p\nmid b\}$, and let $v_p$ be the usual
prime valuation. Recall $\tau=s-E>0$ from \eqref{eq:tau}.

\begin{proposition}\label{prop:dilation}
Fix a positive odd integer $m$. For all sufficiently large primes $p$,
\begin{align}
 p^\tau\rho_i(mp)&\in p^i\Zp,\label{eq:rho-dilation}\\
 p^\tau q_b(mp)&\equiv
       \ch(p)(m+1)^{-S}q_b(m)\pmod p.\label{eq:q-dilation}
\end{align}
In particular, the second congruence at $m=1$ transfers the seed
constant with the nonzero factor $\ch(p)2^{-S}$.
\end{proposition}

\subsection{Dilation of the rational function}

We first compare the rational functions before extracting their
coefficients. In the following calculations $p$ is large enough
that it divides none of the fixed denominators, and $p>m+1$.
Both $(mp)!$ and $(mp+1)!$ have valuation $m$. After removing
$p^m$, their units reduce to $(-1)^m m!$, by Wilson's theorem.
Fermat's theorem treats the fixed powers in $C_{mp}$. Hence
$C_{mp}$ has valuation $(S-DL)m$, and its unit reduces to
\begin{equation}\label{eq:C-unit}
 (-1)^{m(S-DL)}\frac{C_m}{(m+1)^S}.
\end{equation}

In a numerator block with fraction class $a/d$, the factors of
$P_{mp}(pz)$ divisible by $p$ are selected by
$dj+a\equiv0\pmod p$. After division by $p$, their fraction class
is $a'/d$, where $pa'\equiv a\pmod d$ and $1\le a'\le d$.
This permutes the reduced classes of each denominator and hence
permutes $\Theta$.

For example, division by $5$ interchanges the classes $1/3$ and
$2/3$: the first selected factors have
$(3+1/3)/5=2/3$ and $(1+2/3)/5=1/3$. Keeping all reduced classes
ensures that such a permutation leaves the numerator construction
unchanged.

Each block has $Lm$ selected factors. Together with the extra factor
$p(z-rm)$, their product is $p^{DLm+1}P_m(z)$. The unselected
numerator units contribute $(-1)^{DLm}$, since each complete block
of nonzero residues has product $-1$.

In the denominator, the selected indices are $h=py$, $0\le y\le m$.
They give $p^{S(m+1)}\prod_{y=0}^m(z+4y)^S$. The unselected
denominator unit is $(-1)^{Sm}$. The signs cancel:
\[
 m(S-DL)+DLm-Sm=0.
\]
The net valuation is
$(S-DL)m+(DLm+1)-S(m+1)=-s$. Thus, after removing these powers,
the resulting rational functions have the congruence
\begin{equation}\label{eq:R-dilation}
 p^s R_{mp}(pz)\equiv(m+1)^{-S}R_m(z)\pmod p.
\end{equation}
Homogeneity, \eqref{eq:homogeneity}, changes the exponent by $E$:
\begin{equation}\label{eq:T-dilation}
 p^\tau T_{mp}(pz)\equiv(m+1)^{-S}T_m(z)\pmod p.
\end{equation}
This is why the multiplier affects the prime-dilation exponent,
even though it leaves the denominator exponent and exponential
decay estimate unchanged.

\subsection{Extracting coefficients at the poles}

To deduce coefficient congruences from \eqref{eq:T-dilation}, we
must know that reduction modulo $p$ commutes with the local series
expansion. Fix a selected pole $h=py$ and put $z=-4y+u$.
The denominator factorization above shows that
\begin{equation}\label{eq:local-p-integrality}
 u^S p^\tau T_{mp}(p(u-4y))\in\Zp[[u]].
\end{equation}
After the selected powers of $p$ and the pole factor $u^S$ are
removed, all other denominator factors have unit constant term.
Their inverses therefore have coefficients in $\Zp$. The same
factorization reduces to the local expansion of the right side
of \eqref{eq:T-dilation}.

The coefficient of $u^{S-i}$ in \eqref{eq:local-p-integrality}
is $p^{\tau-i}a_{i,py}(mp)$. We may therefore extract it before
or after reduction, obtaining
\begin{equation}\label{eq:selected-coefficients}
 p^{\tau-i}a_{i,py}(mp)
       \equiv(m+1)^{-S}a_{i,y}(m)\pmod p.
\end{equation}

Now consider a pole $h=x+py$ with $1\le x<p$. Substitute
$t=pz-4x$. The extra numerator factor is a unit, the numerator
blocks have $DLm$ selected factors, and the denominator has $m$
selected factors, each of multiplicity $S$. Including $C_{mp}$,
the net valuation is zero. The same local expansion at $z=-4y$
therefore gives, for the base function,
$p^{-i}a^{\rm base}_{i,h}(mp)\in\Zp$.

Multiplication by $W_{mp}$ preserves the bound: its $k$th Taylor
coefficient is an integer and multiplies a base coefficient of order
$i+k$, with valuation at least $i+k$. Consequently
\begin{equation}\label{eq:other-coefficients}
 v_p(a_{i,h}(mp))\ge i\qquad(p\nmid h).
\end{equation}
Summing \eqref{eq:selected-coefficients} and
\eqref{eq:other-coefficients} over all poles proves
\eqref{eq:rho-dilation}.

\subsection{The surviving constant term}

Apply the constant formula \eqref{eq:q}, taking $p>4Bm$ as well.
Every denominator $j\le4bmp$ in that formula is then smaller than
$p^2$, so $v_p(j)\le1$. Multiply the formula by $p^\tau$.
At a pole with $p\nmid h$, \eqref{eq:other-coefficients} leaves
valuation at least $\tau>0$, even when $p\mid j$. At a selected
pole $h=py$, the terms with $p\nmid j$ have valuation at least
$i>0$, by \eqref{eq:selected-coefficients}.

Only the terms $h=py$, $j=pk$ survive. For these terms the upper
limit becomes $k\le4by$, and
$\ch(pk)=\ch(p)\ch(k)$. The surviving sum is therefore
$\ch(p)(m+1)^{-S}$ times the seed constant formula at index $m$.
This proves \eqref{eq:q-dilation} and completes the proof of
Proposition~\ref{prop:dilation}.

%% file: sections/contradiction.tex
\section{Completing the irrationality contradiction}\label{sec:contradiction}

We now prove Proposition~\ref{prop:criterion}. Assume its two
inequalities hold and suppose that at most $B-1$ of
$\beta(2),\ldots,\beta(s)$ are irrational. Choose $B-1$ distinct
even indices $i_1<\cdots<i_{B-1}$ containing all possible
irrational indices, adding further indices if necessary. There
are enough choices, since $s\ge DL\ge10D\ge10B$.

The coefficients $c_j$ have already fixed the common multiplier
$W_n$. We now choose integer weights $w=(w_1,\ldots,w_B)$ on the
$B$ forms to annihilate the columns
\[
 (1^{i_j},2^{i_j},\ldots,B^{i_j})^{\mathsf T},
                  \qquad j=1,\ldots,B-1,
\]
by using their signed maximal minors. Its last entry $w_B$ is nonzero.
Indeed, the corresponding minor is a generalized Vandermonde
determinant at the distinct positive points
$1^2,\ldots,(B-1)^2$, with exponents $i_j/2$. A singular minor
would give a nonzero polynomial with at most $B-1$ monomials
vanishing at $B-1$ positive points. A polynomial with $k$ monomials
has at most $k-1$ distinct positive zeros: factor out its smallest
power and apply Rolle's theorem inductively to its derivative.
This proves the required nonsingularity. For $B=1$, use the empty
determinant $1$ and $w=(1)$.

Form the single sequence
\[
 H_n=\sum_{b=1}^B w_bF_{n,b},\qquad
 q_w(n)=\sum_{b=1}^B w_bq_b(n).
\]
The weights are fixed, so the chosen beta coefficients cancel at
every $n$. All remaining beta values are rational under our
assumption. Let $D_0$ be a common denominator for those rational
values. Proposition~\ref{prop:denominators} and
\eqref{eq:cleared-decay} show that
\begin{equation}\label{eq:integer-sequence}
 D_0\delta_n^S H_n\in\Z,\qquad
 D_0\delta_n^S H_n\longrightarrow0
          \quad(n\to\infty,\ n\text{ odd}).
\end{equation}

The seed vector was chosen to make this sequence nonzero infinitely
often. By \eqref{eq:target},
$q_w(1)=w_B\eta\ne0$. Exclude the finitely many primes dividing
$D_0$ or the numerator or denominator of $q_w(1)$, and take $p$
large enough for Proposition~\ref{prop:dilation}. Its constant
congruence at $m=1$ gives
\[
 p^\tau q_w(p)\equiv\ch(p)2^{-S}q_w(1)\not\equiv0\pmod p.
\]
Every remaining beta term in $p^\tau H_p$ is divisible by $p$ in
$\Zp$, by \eqref{eq:rho-dilation} and the rationality assumption.
Thus $H_p\ne0$ for infinitely many primes $p$.

Equation~\eqref{eq:integer-sequence} now gives infinitely many
nonzero integers tending to zero. Since a nonzero integer has
absolute value at least $1$, this is impossible. Therefore
$I(s)\ge B$, as claimed.

%% file: sections/endpoints.tex
\section{Choosing the endpoints}\label{sec:endpoints}

\subsection{One choice that works for every count}

We now prove Theorem~\ref{thm:family} using one convenient choice
of $r$ and $u$ for every $B$. Set
\[
 r=7,\quad L=18,\quad u=\frac1{50},\quad e_0=\frac{68}{25},
 \qquad A=\frac{11\log11-7\log7}{4}-\log4-\log e_0.
\]
In the second criterion inequality,
\[
 \frac14\log U=\log K+18D\log(18+u)-AS.
\]
The first two terms are the costs from the normalization and the
numerator factors; $A$ measures the decay gained per unit of $S$.
We will bound those costs by $36D\log B+(261/5)D$ and show
$A>4/5$. Thus $S\ge D(66+45\log B)$ will suffice: the coefficient
$45=36/(4/5)$ covers the logarithmic cost, and $66>261/4$ covers
the remaining cost. We choose $s_B$ by rounding $D(66+45\log B)$
up to an even integer, so $S=s_B+1$ exceeds this threshold.

We now verify these bounds and the first criterion inequality.
The following three comparisons are over the rationals:
\begin{align}
 901^4\left(\frac{351}{551}\right)^{66}&<1,
       \label{eq:uniform-f}\\
 (901/50)^{10}&<(163/60)^{29},\label{eq:uniform-log}\\
 \left((4e_0)^4\frac{7^7}{11^{11}}\right)^5e_0^{16}&<1.
       \label{eq:uniform-slope}
\end{align}
Since $163/60<\ep<e_0$, the last two give
\begin{equation}\label{eq:uniform-constants}
 \log(18+u)<\frac{29}{10},\qquad A>\frac45.
\end{equation}
For example, the logarithm of the left side of
\eqref{eq:uniform-slope} is $-20A+16\log e_0$, so it implies
$A>(4/5)\log e_0>4/5$.

The arithmetic cost also has a simple bound. From \eqref{eq:K},
$\lceil18/(p-1)\rceil\le18$ gives
\[
 A_d\le d^{36},\qquad K\le B^{36D},\qquad
 \log K\le36D\log B.
\]
Take $s=s_B$ from \eqref{eq:family}. Then
\[
 S=s+1\ge66D+45D\log B+1>18D.
\]
Raising \eqref{eq:uniform-f} to the $D$th power proves $f(u)<1$.
For the second inequality, \eqref{eq:uniform-constants} gives
\[
 \frac14\log U<36D\log B+\frac{261}{5}D-\frac45S
 \le-\frac35D-\frac45<0.
\]
Thus $U<1$, and Proposition~\ref{prop:criterion} proves
$I(s_B)\ge B$ for every $B\ge1$.

\subsection{Sharper small endpoints}

For particular counts we can use $K$ itself in
\eqref{eq:U-criterion}, instead of the upper bound $B^{36D}$.
The following rational choices satisfy $S>DL$, $f(u)<1$ and
$U<1$; the two inequalities are checked exactly in the supplied
construction checker.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$B$ & $s$ & $r$ & $u$\\
\midrule
1&64&7&$3/250$\\
2&160&7&$21/10\,000$\\
3&364&7&$3/5\,000$\\
4&588&7&$7/25\,000$\\
5&1030&8&$29/50\,000$\\
6&1296&8&$7/20\,000$\\
7&1992&7&$67/1\,000\,000$\\
8&2502&7&$47/1\,000\,000$\\
9&3260&7&$7/200\,000$\\
10&3828&8&$11/100\,000$\\
\bottomrule
\end{tabular}
\end{center}
This proves the finite refinements in Theorem~\ref{thm:family}.
The same rank argument applies in every row; these calculations
only check the decay inequalities.

%% file: sections/count.tex
\section{A bound in terms of the endpoint}\label{sec:count}

Theorem~\ref{thm:family} takes a desired count $B$ and produces
an endpoint. We now reverse that description. For every even $s$,
it gives the computable bound
\begin{equation}\label{eq:inverse}
 I(s)\ge\max\bigl(\{0\}\cup
       \{B\ge1:D_B(66+45\log B)\le s\}\bigr).
\end{equation}
The ceiling disappears here because $s$ is even. To obtain the
simpler formula in Theorem~\ref{thm:main}, we need an explicit
estimate for $D_B$ and control of the intervals between endpoints.

\subsection{The totient estimate and the square-root constant}

\begin{lemma}\label{lem:totients}
For every integer $k\ge1$, with $a=3/\pi^2$,
\begin{equation}\label{eq:totient-bound}
 D_k\le ak^2+k(\log k+2).
\end{equation}
\end{lemma}
\begin{proof}
Counting coprime ordered pairs in $\{1,\ldots,k\}^2$ gives
\[
 2D_k-1=\sum_{d=1}^k\mu(d)\lfloor k/d\rfloor^2,
\]
where $\mu$ is the M\"obius function. The subtraction of $1$
accounts for the only coprime diagonal pair, $(1,1)$. Replacing
each squared floor by $(k/d)^2$ costs at most
$2k\sum_{d=1}^k1/d$. Extending the resulting M\"obius series
to infinity costs at most $k^2\sum_{d>k}d^{-2}\le k$.
Since $\sum_{d\ge1}\mu(d)/d^2=6/\pi^2$, we obtain
\[
 D_k\le ak^2+k\sum_{d=1}^k\frac1d+\frac k2+\frac12
       \le ak^2+k(\log k+2).
\]
\end{proof}

The same absolute-error estimate gives
$D_B=aB^2+O(B\log B)$.
The coefficient $a=3/\pi^2$ is half the density $6/\pi^2$ of
coprime pairs, since $D_B$ counts fractions with numerator no
greater than denominator. Thus the leading endpoint in
\eqref{eq:family} is
\[
 s_B\sim45aB^2\log B.
\]
The coefficient $45$ records the balance used in
Section~\ref{sec:endpoints}: the denominator cost is at most
$36D_B\log B$, while the decay gain per unit of $S=s+1$ is greater
than $4/5$. Their ratio gives $45=36/(4/5)$.

Since $\log B\sim\tfrac12\log s_B$, solving for $B$
gives the constant
\[
 \sqrt{\frac{2}{45a}}=\pi\sqrt{\frac2{135}}=c
\]
in front of $\sqrt{s/\log s}$. The factor $2$ comes from the
logarithm of the quadratic term $B^2$. We next show that this
leading constant already satisfies the required finite inequalities.

\subsection{The unrounded bound for large endpoints}

\begin{proposition}\label{prop:unrounded}
For every even integer $s\ge42\,170$,
\[
 I(s)\ge c\sqrt{\frac{s}{\log s}}.
\]
\end{proposition}
\begin{proof}
The endpoints $s_k$ increase strictly. Between $s_{k-1}$ and
$s_k$, the family guarantees at least $k-1$ irrational values.
Since $x/\log x$ increases for $x>\ep$, it suffices to check
the largest even point in each interval, namely $s_k-2$:
\begin{equation}\label{eq:unrounded-endpoint-test}
 c^2(s_k-2)<(k-1)^2\log(s_k-2),\qquad k\ge26.
\end{equation}
The first interval starts at $s_{25}=42\,170$.

We first prove \eqref{eq:unrounded-endpoint-test} for every
$k\ge256$. We record the error in the totient estimate as a
relative factor $q_k$ and use it to form an upper bound
$\mathcal U(k)$ for $s_k-2$. Put
\[
 \ell=\log k,\qquad b_0=\frac{66}{45}=\frac{22}{15},\qquad
 q_k=1+\frac{\ell+2}{ak},\qquad
 \mathcal U(k)=45ak^2(\ell+b_0)q_k.
\]
Lemma~\ref{lem:totients} gives $D_k\le ak^2q_k$. Together with
the ceiling inequality $2\lceil x/2\rceil-2<x$, this yields
\begin{equation}\label{eq:endpoint-upper}
 s_k-2<D_k(66+45\ell)\le\mathcal U(k).
\end{equation}
It is therefore enough to prove
$c^2\mathcal U(k)<(k-1)^2\log\mathcal U(k)$. Since
$c^2=2/(45a)$, this is
\begin{equation}\label{eq:upper-comparison}
 2(\ell+b_0)\frac{q_k}{(1-1/k)^2}<\log\mathcal U(k).
\end{equation}

Separate the common term $2(\ell+b_0)$ on both sides.
The excess on the left comes from the totient error and from
having only $k-1$ guaranteed values before the next endpoint.
We bound this cost by
\[
 \mathcal T(k)=
 \frac{2(\ell+b_0)((\ell+2)/a+2)}{k(1-1/k)^2},
\]
because
\[
 \frac{q_k}{(1-1/k)^2}-1
   =\frac{((\ell+2)/a+2)/k-1/k^2}{(1-1/k)^2}.
\]
The excess on the right is the margin available to absorb this cost:
\[
 \mathcal G(k)+\log q_k,\qquad
 \mathcal G(k)=\log(45a(\ell+b_0))-2b_0.
\]
As $q_k>1$, it suffices to show $\mathcal T(k)<\mathcal G(k)$.
The margin $\mathcal G$ increases. We will show that the error
bound $\mathcal T$ decreases for $k\ge256$, so a comparison at
$256$ will settle every $k\ge256$. Its logarithmic
derivative with respect to $\ell$ is
\[
 \frac1{\ell+b_0}+\frac1{\ell+2+2a}-1-\frac2{k-1}<0
                       \qquad(k\ge256).
\]
Indeed, $\ell>11/2$, and the sum of the first two terms is
less than $2/11+2/15<1$. It remains to compare the functions
at $k=256$.

Use $\pi<22/7$ and $11/2<\log256<111/20$. Direct rational
comparison gives
\begin{align}
 \mathcal T(256)
 &<2\left(\frac{111}{20}+\frac{22}{15}\right)
   \left(\left(\frac{111}{20}+2\right)\frac{484}{147}+2\right)
   \frac{256}{255^2}<\frac32,\label{eq:tail-T}\\
 45a(\log256+b_0)&>
       45\frac{147}{484}\left(\frac{11}{2}+\frac{22}{15}\right)>95.
       \label{eq:tail-G}
\end{align}
Moreover, $\ep<11/4$ and $(11/4)^9<95^2$, so
$\log95>9/2$. Thus
\[
 \mathcal G(256)>\frac92-\frac{44}{15}=\frac{47}{30}>\frac32.
\]
Monotonicity proves \eqref{eq:upper-comparison} throughout the
infinite range $k\ge256$.

For the remaining $230$ indices $26\le k\le255$, use the exact
totient sums in \eqref{eq:family}. The rational logarithm bounds
specified in Appendix~\ref{app:endpoint-checks} verify
\[
 \frac{(k-1)^2\,\underline{\log}(s_k-2)}{s_k-2}
       -\frac{968}{6615}>\frac{24529}{10^8}.
\]
Here $\underline{\log}(x)\le\log x$ is the explicit rational
lower bound, and $968/6615=2(22/7)^2/135>c^2$.
This proves \eqref{eq:unrounded-endpoint-test} for all remaining
indices, completing the proposition.
\end{proof}

\subsection{Keeping the floor down to the two-value count}

It remains to cover $160\le s<42\,170$. Let $t_k$ be the
sharper endpoint in Section~\ref{sec:endpoints} for $2\le k\le10$,
and let $t_k=s_k$ for $11\le k\le25$. The resulting increasing
list is
\begin{center}
\begin{tabular}{@{}rr@{\qquad}rr@{}}
\toprule
$k$&$t_k$&$k$&$t_k$\\
\midrule
2&160&14&11\,826\\
3&364&15&13\,528\\
4&588&16&15\,262\\
5&1030&17&18\,576\\
6&1296&18&20\,000\\
7&1992&19&23\,820\\
8&2502&20&25\,704\\
9&3260&21&28\,422\\
10&3828&22&30\,766\\
11&7306&23&35\,622\\
12&8180&24&37\,624\\
13&10\,524&25&42\,170\\
\bottomrule
\end{tabular}
\end{center}
On $t_{k-1}\le s<t_k$, we have $I(s)\ge k-1$. To prove the
rounded bound, it is enough for the expression inside the floor
to stay strictly below $k$. Once again, its largest value on the
even endpoints occurs at $s=t_k-2$. The required test is now
\begin{equation}\label{eq:rounded-endpoint-test}
 c^2(t_k-2)<k^2\log(t_k-2),\qquad 3\le k\le25.
\end{equation}
The $23$ exact comparisons in Appendix~\ref{app:endpoint-checks}
give the stronger bound
\[
 \frac{k^2\,\underline{\log}(t_k-2)}{t_k-2}
        -\frac{968}{6615}>\frac{14325}{10^8}.
\]
It follows that
$\lfloor c\sqrt{s/\log s}\rfloor\le k-1\le I(s)$ on every
one of these intervals. They cover all even integers from $160$
through $42\,168$, and Proposition~\ref{prop:unrounded} covers
the rest. This proves Theorem~\ref{thm:main}.

The floor also gives a completely explicit error form:
\[
 I(s)>\left(c-\sqrt{\frac{\log s}{s}}\right)
                \sqrt{\frac{s}{\log s}},\qquad s\ge160\text{ even}.
\]
The coefficient is positive throughout this range. In fact,
$c>19/50$ and $\sqrt{\log160/160}<9/50$, while $\log s/s$
decreases for $s>\ep$. Hence the coefficient is greater than $1/5$.

%% file: sections/checks.tex
\section{Exact arithmetic checks}\label{app:checks}

\subsection{Logarithm bounds and endpoint comparisons}
\label{app:endpoint-checks}

Here is the finite rational calculation used in
Section~\ref{sec:count}. For a rational $x\ge1$, write
$x=2^j y$ with $j\ge0$ and $1\le y<2$, and put
$z=(y-1)/(y+1)$. With $M=18$, define
\[
 L_M(y)=2\sum_{h=0}^{M-1}\frac{z^{2h+1}}{2h+1},\qquad
 R_M(y)=\frac{2z^{2M+1}}{(2M+1)(1-z^2)}.
\]
The positive series $\log y=2\operatorname{atanh}z$ gives
\[
 L_M(y)\le\log y\le L_M(y)+R_M(y).
\]
Applying the same formula to $2$ gives bounds for $\log2$.
Adding $j$ times those bounds gives rational numbers
$\underline{\log}(x)$ and $\overline{\log}(x)$ enclosing
$\log x$. The remainder follows by replacing all denominators
in the tail by $2M+1$ and summing the resulting geometric series.

The checker computes $\varphi(d)$ by counting coprime integers and
then forms $D_k$. For each closed endpoint $s_k$, it computes
\[
 2\left\lceil D_k\left(33+\frac{45}{2}
                     \underline{\log}(k)\right)\right\rceil,
 \qquad
 2\left\lceil D_k\left(33+\frac{45}{2}
                     \overline{\log}(k)\right)\right\rceil.
\]
These integers agree in every required case, thereby isolating the
endpoint exactly. It then performs the following rational comparisons:
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Comparison&Number of cases&Index of smallest margin\\
\midrule
Unrounded, $26\le k\le255$&230&29\\
Rounded, $3\le k\le25$&23&3\\
\bottomrule
\end{tabular}
\end{center}
After subtraction of $968/6615$, the margins are strictly greater
than $24529/10^8$ and $14325/10^8$, respectively, as used in the
proof. All calculations use integer or rational arithmetic. The
checker also verifies the constants in
\eqref{eq:tail-T}--\eqref{eq:tail-G}, the two small floors at
$s=160,364$, and the positive coefficient bound at the end of
Section~\ref{sec:count}.

The elementary bounds on $\pi$ can be verified independently of
decimal approximations. For the upper bound,
\[
 0<\int_0^1\frac{x^4(1-x)^4}{1+x^2}\,dx=\frac{22}{7}-\pi.
\]
For the lower bound $\pi>157/50$, the checker uses Machin's identity
$\pi=16\arctan(1/5)-4\arctan(1/239)$ with eight terms of the
alternating arctangent series and its next-term error bound.

\subsection{Checks of the construction identities}

The positive-definiteness proof in Section~\ref{sec:gram} works for
every $B$. We also check its normalization and the arithmetic
identities by separate finite calculations. At each of the ten
parameter choices in Section~\ref{sec:endpoints}, two partial-fraction
algorithms over the field with $1\,000\,003$ elements agree with
an exact rational calculation of the Gram matrix.

The rational calculation uses explicit moments. Every element of
$\mathcal A$ occurs in $\Lambda$, because the kernel poles are
numerator zeros. With all fractions reduced, put
\[
 \Delta=\prod_{\alpha=v/d\in\Lambda}d^2,\qquad
 V(x)=\prod_{\alpha=v/d\in\Lambda\setminus\mathcal A}(d^2x+v^2).
\]
Then $\prod_{\alpha\in\Lambda}(x+\alpha^2)/Q(x)=V(x)/\Delta$.
For $0\le k<S$, the elementary beta integral gives
\begin{equation}\label{eq:moments}
 \frac1{2\pi}\int_{-\infty}^{\infty}
                   \frac{y^{2k}}{(y^2+4)^S}\,dy
 =2^{2k-4S+2}\frac{(2k)!(2S-2k-2)!}{k!(S-k-1)!(S-1)!}.
\end{equation}
Thus $M_{b,j}/C_1$ is $\sigma/\Delta$ times the moment functional
in \eqref{eq:moments} applied to $xV(x)h_b(x)h_j(x)$. The largest
moment index is $DL/2+N-1<S$, so every integral used is convergent.

At the ten endpoints, the computations check $385$ rational Gram
entries, $55$ positive leading principal minors and ten integer
adjugate identities. Full rational computations at
$(B,s,r)=(1,20,3),(2,24,3)$ and $n=1,17,19$ also check the
coefficient and constant congruences and grouped integrality.
These smaller parameter sets test identities; decay is checked
at the stated theorem endpoints.

Run \path{checks/verify_construction.py} for the construction
identities and \path{checks/verify_endpoints.py} for the endpoint
comparisons. Both use only the Python standard library and should
be run without \texttt{-O}.

\subsection{Independent audit}

An independent mathematical audit reported on 5 November 2026
found no substantive error or gap in the 19-page revision identified
in the accompanying audit record. The reviewer checked the general
arguments and independently reproduced the finite calculations,
without running or importing the supplied checkers. The audit
recommended the explanation of uniformity now included in
Section~\ref{sec:profile-sum}; no mathematical correction was requested.
It was not formal verification or a fresh audit of all cited literature.

%% file: sections/earlier-count.tex
\section{The counting consequence of the earlier bound}
\label{app:earlier-count}

We justify the bound $I(s)\ge0.21\sqrt{s/\log s}$ used in the
introduction to compare the present result with \cite{Tind}.
The application of Fischler's criterion in \cite[Section~7]{Tind}
gives a lower bound for the span including $1$. With the parameter
estimates from that section, it yields
\[
 \dim_\Q\operatorname{span}_\Q\{1,\beta(2),\ldots,\beta(s)\}
 \ge 1+(c_*+o(1))\sqrt{\frac{s}{\log s}},
 \qquad c_*=0.2174562348\ldots,
\]
as $s$ tends to infinity through multiples of $34$.
All rational beta values lie in $\Q\cdot1$, and each irrational
value adds at most one dimension. The dimension on the left is
therefore at most $1+I(s)$, so
\[
 I(s)\ge(c_*+o(1))\sqrt{\frac{s}{\log s}}
 \qquad(34\mid s).
\]

For an arbitrary large even $s$, put $t=34\lfloor s/34\rfloor$.
Then $I(s)\ge I(t)$ and
\[
 \frac{\sqrt{t/\log t}}{\sqrt{s/\log s}}\longrightarrow1.
\]
Since $c_*>0.21$, the preceding estimate gives
$I(s)\ge0.21\sqrt{s/\log s}$ for every sufficiently large even $s$.